\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.04in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,microtype,xcolor,hyperref}
\definecolor{ink}{RGB}{23,69,89}
\hypersetup{colorlinks=true,citecolor=ink,urlcolor=ink,linkcolor=ink,
pdftitle={Almost sure convergence under monotonically improving Markov policies},
pdfauthor={Christopher D. Long}}
\newcommand{\E}{\mathbb E}

\newcommand{\1}{\mathbf{1}}
\newcommand{\norm}[1]{\lVert #1\rVert_\infty}
\newcommand{\hdr}[1]{\par\bigskip{\color{ink}\large\bfseries #1}\par\smallskip}
\newcommand{\pf}{\textit{Proof.}\enspace}
\newcommand{\qed}{\unskip\nobreak\hfill$\square$\par}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Almost sure convergence under\\[3pt] monotonically improving Markov policies\par}
\vspace{10pt}
{\large Christopher D. Long}\\[4pt]
{\small December 24, 2026}
\end{center}
\begin{quotation}\small
\textbf{Abstract.}
For finite-state decision processes with arbitrary action sets and bounded rewards, we construct a deterministic Markov policy whose empirical rewards and state frequencies converge almost surely from every restart. The expected limiting reward from each fixed state increases weakly with the restart date and tends to the optimal value, uniformly over states. One policy works for both expected lower and upper average rewards. This answers Question 2 of Hill's 1999 survey. Discounted occupation measures identify classes on which a limiting rule has the correct mean. We approximate this rule more accurately inside those classes and advance the switching date at each state by its distance to a state of strict potential loss.
\end{quotation}
\hdr{1. Introduction}
An approximately optimal policy can remain equally far from the optimum at every restart. Hill and van der Wal \cite{HW} asked for a stronger property. For each state, delaying the start of the policy by one date should never decrease the continuation payoff, and successive delays should bring the payoff to the value. They proved existence results for discounted and one-sided total rewards and for leavable gambling. Hill \cite[Section 5, Q2]{Hill} asked whether the same property holds for the long-run frequency of a goal set.

Even one decision state illustrates the difficulty. Give it reward one and offer survival probabilities $1-2^{-j}$ for $j\ge1$, with failure leading to a zero-reward absorbing state. Every stationary choice gives limiting average zero almost surely. Yet the value is one. Taking $j$ sufficiently large and increasing it by one at each date makes the probability of eternal survival arbitrarily close to one. Its successive tail products increase to one. In a general process, a change that improves one state's continuation may lower that of a predecessor.

Theorem 1 gives a common policy with monotone continuation values and almost sure convergence. We separate two issues. First, the process must eventually remain in a class with the correct empirical mean. Second, the total expected loss on a later restart must be smaller than the loss avoided at a change of policy. The construction allows the approximation required by the second condition to be chosen after each preceding rule has been fixed.

Almost sure convergence for near-optimal policies follows already from \cite{Bierth,FP}. Our contribution is to obtain convergence together with monotone improvement to the value at every state. Section 8 compares the guarantees.

\newpage
\hdr{2. Model and main result}
Let $S$ be a nonempty finite set. At $i\in S$ the available choices form an arbitrary nonempty set $\mathcal A_i\subset[0,1]\times\Delta(S)$. Choosing $(r,p)$ earns $r$ and moves to the next state with distribution $p$. Bounded rewards reduce to this form by a positive affine transformation. A decision rule chooses one pair at each state. A deterministic Markov policy is a sequence of rules $f_0,f_1,\ldots$. In taking suprema we allow history dependence and any randomization for which the choices and the induced countably additive law are well defined.

Write $X_s$ for the state and $r_s$ for the reward at date $s$. For a fixed policy, $\E_{t,i}$ refers to starting in state $i$ with rule $f_t$ and continuing with its successors. Put
\[
 A_{t,n}=\frac1n\sum_{s=t}^{t+n-1}r_s,\qquad
 Z_{t,n}(j)=\frac1n\sum_{s=t}^{t+n-1}\1_{\{X_s=j\}} .
\]
Write $V^-(i)=\sup_\sigma\E_i^\sigma\liminf_n A_{0,n}$ and $V^+(i)=\sup_\sigma\E_i^\sigma\limsup_n A_{0,n}$.

\textbf{Theorem 1 (almost sure convergence and improvement).}
$V^-=V^+=:V$. Given $\varepsilon>0$, there is one deterministic Markov policy such that from every restart $(t,i)$ the empirical state distribution $Z_{t,n}$ converges almost surely and
\begin{equation}
 A_{t,n}\ \longrightarrow\ V_\infty:=\lim_{s\to\infty}V(X_s)
 \qquad\text{almost surely and in }L^1. \label{main}
\end{equation}
The common continuation value $W_t(i)=\E_{t,i}V_\infty$ satisfies
\begin{equation}
 V(i)-\varepsilon\le W_t(i)\le W_{t+1}(i)\le V(i),\qquad
 \lim_{t\to\infty}\norm{W_t-V}=0. \label{mi}
\end{equation}
The limit in \eqref{main} can be random. In particular, the averages of expected rewards also converge to $W_t(i)$ for each restart.

\textbf{Corollary 2 (Hill's Question 2).}
Every finite-state goal problem with arbitrary menus admits a monotonically improving limit-optimal Markov strategy for the average time in the goal. The same strategy works with either liminf or limsup.

\pf Take $r=\1_G(i)$ for a goal set $G$. Counting the next state instead changes an average by at most $1/n$. In Definition 2.1 of \cite[pp.~464--465]{HW} the test state is arbitrary and independent of the history. For a Markov policy, extending a conditioning prefix by one state advances the policy tail by one rule, as in the tail notation of \cite[p.~466]{HW}. Equation \eqref{mi} compares all such tails at every test state, even after histories of probability zero. Its limit gives limit optimality. Equation \eqref{main} identifies both payoffs.\qed

\newpage
\hdr{3. A potential and the classes that realize it}
All vector inequalities are componentwise. For $0<\lambda<1$ let $q=1-\lambda$ and let $u_\lambda$ be the unique fixed point of the contraction
\[
 u_\lambda(i)=\sup_{(r,p)\in\mathcal A_i}\{\lambda r+qpu_\lambda\}.
\]
Select admissible rules with reward column $r_\lambda$ and transition matrix $P_\lambda$ such that
\[
 0\le e_\lambda=u_\lambda-\lambda r_\lambda-qP_\lambda u_\lambda\le\lambda^2\1,
 \qquad M_\lambda=\lambda\sum_{h\ge0}q^hP_\lambda^h .
\]
Here $\1$ denotes the all-ones vector. Each row is chosen within the menu, using only the definition of supremum. The $M_\lambda$ are stochastic. Along a subsequence of $\lambda=1/N$ tending to zero, take simultaneous limits
\[
             (u_\lambda,P_\lambda,r_\lambda,M_\lambda)\to(u,P,r,M).
\]
For any fixed admissible pair at $i$, passage to the limit gives $pu\le u(i)$. Thus under any policy $u(X_s)$ is a bounded supermartingale with limit $U$.

\textbf{Lemma 3.} Under every policy $\limsup_n A_{0,n}\le U$ almost surely. Moreover
\begin{equation}
                    MP=M,\qquad Mr=u,\qquad Mu=u. \label{identities}
\end{equation}

\pf For the chosen action $(r_s,p_s)$ and fixed $\mu\in(0,1)$,
\[
 r_s\le p_su_\mu+\mu^{-1}\big(u_\mu(X_s)-p_su_\mu\big).
\]
Replacing $p_su_\mu$ by $u_\mu(X_{s+1})$ in the averages costs $o(1)$ almost surely by the strong law for bounded martingale differences. Indeed the innovations have conditional mean zero given the history through action selection. The difference term then telescopes. Since the averages of $u(X_s)$ tend to $U$, the upper average is at most $U+\norm{u_\mu-u}$. Intersect these probability-one events along the countable subsequence and let $\mu$ tend to zero. In particular $V^+\le u$.

The first two identities follow from
\[
 M_\lambda=\lambda I+qM_\lambda P_\lambda,\qquad
 u_\lambda=M_\lambda r_\lambda+\lambda^{-1}M_\lambda e_\lambda .
\]
For the third, $P_\lambda u\le u$ gives $Mu\le u$. The limiting pairs lie in the menu closures. For every fixed $\mu$, continuity in the pair gives $\mu r+(1-\mu)Pu_\mu\le u_\mu$. Multiplying by $M$ and using $MP=M$ gives $Mr\le Mu_\mu$. Passing to the limit yields $u\le Mu$.\qed

\newpage
Let $C$ be the union of the supports of the rows of $M$. By \eqref{identities} these rows are invariant distributions of $P$. The finite-chain decomposition into closed irreducible classes shows that $C$ is a nonempty union of such classes. For each class $K\subset C$, let $\nu_K$ be its stationary distribution extended by zero outside $K$.

\textbf{Lemma 4.} For every such class there is a constant $a_K$ satisfying
\begin{equation}
                u|_K=a_K\1,\qquad \nu_Kr=a_K. \label{mean}
\end{equation}

\pf Since $Pu\le u$, the minimum of $u$ in $K$ propagates to all successors and hence to all of $K$. Multiplying the fixed-$\mu$ inequality of Lemma 3 by $\nu_K$ gives $\nu_Kr\le\nu_Ku_\mu$, so $\nu_Kr\le a_K$. Each row of $M$ is a mixture of the $\nu_K$. Equality $Mr=Mu$ forces equality in every class appearing with positive weight in any row. This is exactly the selection made by $C$.\qed

\hdr{4. Approaching and remaining in the selected classes}
Take a further subsequence on which the directed support graph of $P_\lambda$ and the set $B=\{i:(u-P_\lambda u)(i)>0\}$ are fixed. There are finitely many patterns. Use this graph, which may have more edges than the graph of $P$, for all distances. Let $d(i)$ be the distance to $B$, infinite if unreachable. Set $a(i)=d(i)$ for finite distances and zero otherwise, and $D=\max_i a(i)$.

\textbf{Lemma 5.} Given $0<c<1$, one can choose arbitrarily large $N$ and an admissible rule $(Q,b)$ with the fixed graph and strict-loss set $B$ such that
\begin{align}
 0\le u-Q^m u&\le \frac{c}{D+1}\1\quad(1\le m\le N), \label{loss}\\
 \min_i\Pr_i^Q(\tau_C<N)&\ge 1/2,\qquad
 \tau_C=\inf\{s\ge0:X_s\in C\}. \label{entry}
\end{align}
On $C$ each transition row and reward differ from their limits $P(i,\cdot)$ and $r(i)$ by at most $\eta=c/[2(D+1)N]$ in total variation and absolute value respectively.

\pf For $\lambda=1/N$ in the subsequence, let $L_N=\norm{u-P_\lambda^Nu}$. Since $u-P_\lambda^hu$ increases componentwise with $h$,
\[
 u-M_\lambda u\ge q^N(u-P_\lambda^Nu),\qquad
 (M_\lambda\1_{C^c})(i)\ge(1-q^N)\Pr_i^{P_\lambda}(\tau_C\ge N).
\]
The second bound counts the first $N$ dates on a miss. Both left sides vanish in the limit by \eqref{identities} and the definition of $C$. As $q^N\to e^{-1}$, both $L_N$ and the largest miss probability tend to zero.

\newpage
Choose $N$ with $L_N\le c/[2(D+1)]$ and miss probability at most $1/2$. Outside $C$ use the rule at $1/N$. On $C$ take the rows and rewards from a later member of the same subsequence within the specified tolerance. The assembled rule has the same support and loss patterns row by row. It preserves \eqref{entry} since play before entry is unchanged.

For comparison use a matrix $\widehat Q$ with rows $P$ on $C$ and $P_\lambda$ elsewhere. After first entry the comparison chain loses no potential by \eqref{mean}. Before entry its expected loss through any $m\le N$ is at most $L_N$, by dropping the nonnegative losses after entry from the $P_\lambda$ chain. The row distance between $Q$ and $\widehat Q$ is at most $\eta$. Telescoping the difference of their $m$th powers on $u$ gives a bound $m\eta$, since $0\le\widehat Q^ju\le\1$. Thus $0\le u-Q^mu\le (L_N+N\eta)\1$, proving \eqref{loss}. The comparison matrix need not be admissible.\qed

\hdr{5. Construction and pathwise convergence}
Choose budgets $c_k$, rules $(Q_k,b_k)$ and lengths $N_k$ recursively for $k\ge1$. Before selecting rule $k$, choose
\[
 0<c_k\le2^{-k-1}\min(1,\varepsilon,m_1,\ldots,m_{k-1}).
\]
Use Lemma 5 with $c=c_k$, taking $N_k$ strictly increasing along the subsequence. With $\ell_k=u-Q_ku$ define
\[
 m_k=\min_{i:\,d(i)<\infty}(Q_k^{d(i)}\ell_k)(i),
\]
with value one for an empty minimum. A shortest path shows every term is positive. Thus even if the margins approach zero, the construction gives
\begin{equation}
           \sum_{k\ge1}c_k<\varepsilon,\qquad \sum_{j>k}c_j<m_k. \label{budget}
\end{equation}
The margin uses the assembled rule, including the more accurate choices on $C$.

Set $T_0=0$ and $T_k=T_{k-1}+N_k+D$. At $i$ use rule $k$ on dates
\begin{equation}
     [T_{k-1}-a(i),T_k-a(i))\cap\mathbb N_0 . \label{switch}
\end{equation}
At each state these intervals partition the nonnegative dates. All states use rule $k$ on $[T_{k-1},T_{k-1}+N_k)$. During the next $D$ dates some may have advanced to rule $k+1$. Write $R_s$ and $g_s$ for the actual matrix and reward column at date $s$. Both $R_s\to P$ and $g_s\to r$ since the selected subsequence indices tend to infinity and the state set is finite.

\newpage
\textbf{Lemma 6.} From every restart the process eventually stays in a single class $K\subset C$ almost surely. Its empirical distribution converges to $\nu_K$ and its average reward converges to $U=a_K$.

\pf Conditional on the past at the start of each full homogeneous interval after the restart, \eqref{entry} gives a probability at least $1/2$ of visiting $C$ during the interval. Conditional iteration bounds the probability of missing any $j$ successive full intervals by $2^{-j}$. Taking a countable union over starting intervals shows there are infinitely many visits almost surely.

Count a departure whenever $X_s$ belongs to one of the selected classes and $X_{s+1}$ lies outside that same class, even if it belongs to another selected class. At a state using rule $k$ the conditional departure probability is at most $\eta_k=c_k/[2(D+1)N_k]$ by closedness under $P$. Rule $k$ can occur anywhere only during $[T_{k-1}-D,T_k)$, so the expected number of departures is bounded by
\[
                \sum_k(N_k+2D)\eta_k\le\sum_k c_k<\infty.
\]
Hence there are only finitely many departures. Together with infinitely many visits this proves eventual residence.

For each $j$, the differences $\1_{\{X_{s+1}=j\}}-R_s(X_s,j)$ are bounded martingale differences. Their averages vanish almost surely. Endpoint cancellation and $R_s\to P$ give $Z_{t,n}-Z_{t,n}P\to0$. On eventual residence in $K$, any cluster point is supported on $K$ and invariant, hence equals $\nu_K$. Using $g_s\to r$ and \eqref{mean} gives $A_{t,n}\to\nu_Kr=a_K=U$. This reasoning takes place on a probability-one event without conditioning the transitions on future residence. Boundedness gives convergence in $L^1$.\qed

\hdr{6. Comparing consecutive continuations}
Put $F_t(i)=\E_{t,i}U$, the common continuation payoff by Lemma 6. By telescoping expectations and using nonnegative losses,
\begin{equation}
 u(i)-F_t(i)=\E_{t,i}\sum_{s\ge t}(u-R_su)(X_s),\qquad F_t=R_t F_{t+1}. \label{account}
\end{equation}
From any restart the expected loss during $[T_{k-1},T_k)$ is at most $c_k$. Indeed, by \eqref{loss} the homogeneous part or any suffix costs at most $c_k/(D+1)$ in expectation. During the remaining $D$ dates, only $B$ can incur positive losses. These states have distance zero and still use rule $k$, so each date costs at most $c_k/(D+1)$ by \eqref{loss} with $m=1$.

Thus $F_t\ge u-\varepsilon\1$ and $F_t\to u$ uniformly by \eqref{budget}. Each shifted sequence is admissible, so $F_t\le V^-\le V^+\le u$ by Lemma 3. This identifies $V^-=V^+=u$, proving \eqref{main}.

\newpage
\textbf{Completion of the proof of Theorem 1.}
Fix $i$ with $d(i)=d<\infty$ and let $t=T_k-d-1$, its last date under rule $k$. Every shortest path from $i$ to $B$ has remaining distance $d-h$ at step $h$. At date $t+h$ the state on that path is therefore exactly on its last date under rule $k$. All terms contributing to $(Q_k^d\ell_k)(i)$ follow such paths. Consequently, the loss at $T_k-1$ alone gives
\[
                    u(i)-F_t(i)\ge(Q_k^d\ell_k)(i)\ge m_k .
\]
Starting one date later at $i$, the common graph precludes reaching $B$ before $T_k$. Hence
\[
                    u(i)-F_{t+1}(i)\le\sum_{j>k}c_j<m_k.
\]
This includes $d=0$. At infinite distance no reachable state can incur loss, so both deficits vanish. This also handles $B=\varnothing$.

Finally let $w_t=F_t-F_{t+1}$. At states where the index does not change, \eqref{account} gives $w_t(i)=R_t(i,\cdot)w_{t+1}$. Elsewhere $w_t(i)\le0$ by the switch comparison. Thus $\norm{w_t^+}\le\norm{w_{t+1}^+}$, where the positive part is taken componentwise. Iterating and using $F_t\to u$ gives $w_t\le0$, proving \eqref{mi} with $W_t=F_t$.\qed

\hdr{7. Why the limiting matrix alone is insufficient}
Consider three states $x,g,b$ with absorbing $g,b$, and reward one only at $g$. At $x$ choose $0<p\le1/2$ and move to $g,b,x$ with probabilities $p,p^2,1-p-p^2$. Repeating $p$ gives success probability $1/(1+p)$, so $V(x)=1$ although the first choice always risks failure.

With $q=1-\lambda$, the stationary discounted payoff from $x$ is
\[
                    \frac{qp}{\lambda+q(p+p^2)} .
\]
For small $\lambda$ the maximum is attained at $p=\sqrt{\lambda/q}$, which also solves the Bellman equation. The limiting transition matrix is the identity. Its closed class $\{x\}$ has mean reward zero despite $V(x)=1$. In contrast, the discounted occupation mass at $x$ from $x$ is $\lambda/(\lambda+q(p+p^2))\to0$, so the selected set is precisely $\{g,b\}$. Replacing $C$ by all recurrent states of $P$ would invalidate Lemma 4.

The example also explains why the limit in \eqref{main} is allowed to depend on the trajectory. Any policy at $x$ gives a positive probability of reaching $b$ immediately. Requiring convergence almost surely to the deterministic number $V(x)$ would be impossible.

\newpage
\hdr{8. Relation to previous work}
Demko and Hill \cite[Theorem 2 and the following corollary and remarks]{DH} obtained simultaneous near-optimality for several average criteria for a single goal state. Their proof approximates a stationary rule in the closure by admissible Markov decisions with summable errors. They explain in Section 4 why their return-time argument does not directly extend to arbitrary goal sets.

Bierth \cite[Theorem 3.3, (3.12)--(3.15)]{Bierth} obtains a deterministic Markov policy with coincident average criteria. Equality of the expected upper and lower averages forces their nonnegative pathwise gap to vanish almost surely. His construction approximates one fixed near-optimal stationary rule in the closure. In Section 7 every such rule has payoff strictly below one at $x$, even allowing $p=0$.

Feinberg and Park \cite[Theorem 3.1, Lemma 3.4 and Theorem 4.9]{FP} obtain persistent near-optimality with coincident criteria and exact optimality on communicating classes. Outside their union a fixed error allowance neither orders successive tails nor forces their errors to vanish. Venel and Ziliotto \cite{VZ} study strong uniform value in more general models.

Hill and van der Wal \cite[Theorems 3.1 and 5.1]{HW} used decreasing error tolerances and long runs of stationary rules in their work on monotonically improving limit-optimal strategies. The distinction here is that the date of a change depends on the distance to strict loss in a common graph of admissible rules. This deals with states where the current row preserves the value but later rows at the same state can differ. Choosing those dates after the classwise approximations retains the shortest-path comparison and permits a summable bound on departures.

\textbf{Other average criteria.} The four average criteria share the same value and the same continuation payoffs for the constructed policy. Indeed, bounded convergence identifies the two limits of expected averages, and for arbitrary competitors Fatou's lemma puts the lower and upper limits of expectations between the expected lower and upper averages. No uniform bound over restart dates on the time to approach a finite-horizon mean is asserted.

\end{document}